\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.85in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\usepackage{microtype}
\newcommand{\src}[1]{\href{https://github.com/gpartin/LeanHelmholtzDerivation/blob/aa24872b9e8de9400135958fa57bbfac037e4287/LeanHelmholtzDerivation/#1.lean}{\texttt{#1.lean}}}

\title{Native Helmholtz equations and finite-box stationary response from a reciprocal two-field action}
\author{Greg D. Partin\\Emergent Physics Lab}
\date{Version 1.1, January 2027}
\hypersetup{pdftitle={Native Helmholtz equations and finite-box stationary response from a reciprocal two-field action},pdfauthor={Greg D. Partin},pdfsubject={Lean 4 formalization; conditional mathematical results},pdfkeywords={Helmholtz equation, finite lattice, standing modes, Green response, formalization}}
\begin{document}
\maketitle
\begin{abstract}
For the selected transverse linearizations of a fixed reciprocal two-field lattice action, we formalize the exact equivalence between the centered native update of a monochromatic mode and its discrete spatial Helmholtz equation. The massless regulator tangent admits a real standing-mode equivalence, a nonzero periodic witness, and a conditional fixed-scale continuum residual bound with coefficient 12. The separate matter tangent retains the exact native rest-gap term 361. On finite lattices with bijective neighbor shifts, a spring-energy identity gives a spectral enclosure of $[0,96]$ and the shifted matter enclosure $[361,457]$. For spectral parameters outside the respective enclosures, every real finite source has a unique stationary response. The massless finite Green response reconstructs that solution by superposition. These are Lean 4 checked mathematical results of the specified action, not an experimental validation, arbitrary-data continuum convergence, nonlinear wave solution, or an outgoing infinite-volume Green kernel.
\end{abstract}
\section{Scope and fixed starting point}
The purpose is to derive a spatial stationary equation from a time-dependent native update, rather than to adopt a continuum Helmholtz equation as the starting law. The source is the canonical V3.7 action formalized in the pinned C19Core repository \cite{core}. Its reciprocal complex fields $\Psi$ and $\chi$ are defined on a cubic-neighbor geometry. The selected transverse variations here are evaluated at the uniform reference $(\Psi,\chi)=(0,19)$; this is a mathematical linearization reference, not a finding that a physical occupied universe attains that state. The action, sixth-power regulator well, reciprocal couplings, centered step and stencil are imported unchanged.

Write $g$ for the native lattice geometry, $i$ for a site and $i+n$ for its neighbor in direction $n$. There are six axial directions of weight 2 and twelve face-diagonal directions of weight 1. The directed weights sum to 24; the center is the nineteenth stencil site. The scalar spring operator on a profile $u$ is
\begin{equation}
 (Su)_i=2\sum_{n}w_n\bigl(u_{i+n}-u_i\bigr).
 \label{eq:spring}
\end{equation}
The weighted second moment supplies the continuum coefficient 12. The force readout uses the action's already formalized first variations, not a newly fitted frequency, spatial stiffness, or source. All constants below are native dimensionless coefficients; no physical clock or ruler has been calibrated. Source statements and public axiom audit are pinned in \cite{owner}.
\newpage
\section{Exact native monochromatic equivalence}
Let $h\in\mathbb R$ be the time step, $q\in\mathbb C$ a mode multiplier and $u$ a complex scalar profile in the selected tangent. The action-derived forces for regulator and matter respectively are
\begin{equation}
 F_\chi u=Su,\qquad F_\Psi u=Su-361u.
 \label{eq:forces}
\end{equation}
These are the conclusions of \texttt{regulator\_\allowbreak{}tangent\_\allowbreak{}force\_\allowbreak{}from\_\allowbreak{}action} and \texttt{matter\_\allowbreak{}tangent\_\allowbreak{}force\_\allowbreak{}from\_\allowbreak{}action} in \src{MasslessTangent} and \src{NativeHelmholtz}. Since $361=19^2$, it is an action-derived native rest-gap-squared term and is not an inferred electron mass in SI units. No new physical parameter is imposed in (\ref{eq:forces}).

The exact centered tangent step, written for consecutive layers $a,b$, is
\begin{equation}
 T_h(a,b,Fb)=2b-a+h^2 Fb.
\end{equation}
For monochromatic layers $u,qu,q^2u$, the native one-step statement at every site is equivalent to
\begin{align}
 (q^2-2q+1)u_i&=h^2q(Su)_i &&(\chi),\label{eq:discchi}\\
 (q^2-2q+1)u_i&=h^2q\bigl((Su)_i-361u_i\bigr) &&(\Psi).\label{eq:discpsi}
\end{align}
This is an exact algebraic equivalence in both directions, for quantified $h,q,u$; it does not divide by $q$ or presume a continuum frequency. The relevant statements are \texttt{massless\_\allowbreak{}monochromatic\_\allowbreak{}step\_\allowbreak{}iff\_\allowbreak{}spatial} and \texttt{monochromatic\_\allowbreak{}step\_\allowbreak{}iff\_\allowbreak{}spatial}, together with their action-form equivalences.

For the massless regulator, a real standing mode is $c_i\cos\phi$, with phase increment $\theta$. Define the centered-time symbol
\begin{equation}
 \tau(\theta)=2(1-\cos\theta).
\end{equation}
The three-layer residual of the normalized native step $h=1$ equals
\begin{equation}
 -\cos\phi\,\bigl((Sc)_i+\tau(\theta)c_i\bigr).
\end{equation}
Thus the native update holds for every phase and site if and only if
\begin{equation}
 (Sc)_i+\tau(\theta)c_i=0\qquad\text{at every site }i.
 \label{eq:nativeH}
\end{equation}
The all-phase requirement permits the converse, including phase zero. This is the theorem \texttt{action\_\allowbreak{}real\_\allowbreak{}harmonic\_\allowbreak{}iff\_\allowbreak{}spatial}, in \src{ActionRealStep}; the residual itself is in \src{RealHarmonic}. In particular, the exact time symbol is not replaced by $\theta^2$ at nonzero native spacing.

The analysis is not restricted to the zero mode. For the periodic cubic geometry of side $N$ ($N\ne0$) the imported axis character supplies a profile and phase multiplier. Under $h^2\rho_N\le4$, where $\rho_N$ is the native axis stencil rate at the corresponding angle, \texttt{periodic\_\allowbreak{}axis\_\allowbreak{}mode\_\allowbreak{}exact} proves the centered step for every tick and site; \texttt{periodic\_\allowbreak{}axis\_\allowbreak{}mode\_\allowbreak{}nonzero} proves that the complex amplitude never vanishes. These statements are in \src{PeriodicAxisMode}. At $N=1$ the spatial character can degenerate to a constant; nonzero amplitude does not imply nonconstant spatial structure. The stability condition is a condition of this constructed tangent mode, not a theorem about nonlinear wave histories.
\newpage
\section{Conditional continuum Helmholtz residual}
Consider the massless real stationary profile $c$ at lattice spacing $\epsilon$, with a supplied spatial Hessian $H$ and a fourth-order spatial Taylor control $M$ as defined in the imported spatial-consistency predicate. Let $\omega$ be fixed and represent a phase increment $\theta=\epsilon\omega$ in the normalized-step formulation. The following two error contributions are derived independently:
\begin{align}
 \bigl|(Sc)_i-12\epsilon^2\operatorname{tr}H_i\bigr|&\le24M\epsilon^4,\label{eq:spatial_err}\\
 \bigl|\tau(\theta)-\theta^2\bigr|&\le\tfrac53 r^4,
 \quad 0\le r,\quad |\theta|\le2r\le1.\label{eq:temp_err}
\end{align}
The first uses the C19 second moment and the explicit Taylor hypothesis; the second uses the imported centered-time cosine estimate. See \src{SpatialConsistency}, \src{TemporalConsistency} and \src{NativeToContinuum} for their combined use. Choosing $r=\epsilon R$ with the formal sign and angle conditions retained, assume the \emph{exact native} stationary relation (\ref{eq:nativeH}) holds at a specified site with $\theta=\epsilon\omega$. Rearrangement gives the identity
\begin{multline}
 \epsilon^2(12\operatorname{tr}H_i+\omega^2c_i)\\
 =-\bigl((Sc)_i-12\epsilon^2\operatorname{tr}H_i\bigr)
 -\bigl(\tau(\epsilon\omega)-(\epsilon\omega)^2\bigr)c_i.
\end{multline}
For $\epsilon\ne0$, $0\le\epsilon R$ and $|\epsilon\omega|\le 2\epsilon R\le1$, the actual formal theorem is
\begin{equation}
 \boxed{\bigl|12\operatorname{tr}H_i+\omega^2c_i\bigr|
 \le \epsilon^2\Bigl(24M+\tfrac53 R^4|c_i|\Bigr).}
 \label{eq:residual}
\end{equation}
This is \texttt{exact\_\allowbreak{}native\_\allowbreak{}normalized\_\allowbreak{}bound} in \src{UniformRefinement}. It starts from an exact discrete stationary mode and does not assume that its continuum residual vanishes.

More precisely, suppose there is a sequence of exact native profiles $c_j$ with geometries $g_j$, supplied Hessians $H_j$, $\epsilon_j\ne0$ tending to zero, and the same $M,\omega,R$. Let the spatial Taylor, sign, angle and exact native relation hypotheses hold at every relevant step, at the specified site. Suppose also that there is a uniform capacity bound $K$ such that
\[
 24M+\tfrac53R^4|c_j(i)|\le K\quad\text{for every }j.
\]
Then \texttt{exact\_\allowbreak{}native\_\allowbreak{}family\_\allowbreak{}helmholtz\_\allowbreak{}residual\_\allowbreak{}tends\_\allowbreak{}zero} in \src{UniformRefinement} proves
\begin{equation}
 12\operatorname{tr}H_j(i)+\omega^2c_j(i)\longrightarrow0.
\end{equation}
The corresponding continuum target, for a profile with the appropriate Hessian and field interpretation, is
\begin{equation}
 12\Delta u+\omega^2u=0.
 \label{eq:continuum}
\end{equation}
This is a \emph{conditional pointwise residual limit}, not a construction of a full refining family, a compactness argument for the fields, or a general convergent initial-value method. In particular, existence of native families satisfying all the uniform hypotheses is not proved by (\ref{eq:residual}). The fixed native matter gap is separate: it cannot be silently removed, treated as a physical mass, or scaled to a finite continuum gap by this regulator refinement argument.
\newpage
\section{Finite-box energy and spectral enclosures}
Let the site type be finite, with each native directed neighbor shift a permutation. Work on real scalar profiles. A change of index under each neighbor shift gives
\begin{equation}
 \sum_i (Sc)_i=0.
\end{equation}
Hence a spatial mode $(Sc)_i+\tau c_i=0$ with $\tau\ne0$ satisfies $\sum_i c_i=0$; the exact native harmonic result uses $\tau(\theta)\ne0$. These statements are in \src{FiniteBoxMean}. This is a sum identity for the finite operator, not a time-dependent conservation law for arbitrary nonlinear fields.

Define the directed-bond quadratic form
\begin{equation}
 E(c)=\sum_n w_n \sum_i\bigl(c_{i+n}-c_i\bigr)^2.
\end{equation}
Finite summation and the permutation property yield an exact integration-by-parts identity:
\begin{equation}
 \sum_i c_i(Sc)_i=-E(c), \qquad E(c)\ge0.
 \label{eq:energy}
\end{equation}
Indeed for each direction, $2c_i(c_{i+n}-c_i)=-(c_{i+n}-c_i)^2+c_{i+n}^2-c_i^2$, and the final two sums cancel. For $\tau$ satisfying the homogeneous spatial equation, multiplication by $c_i$ and summation give the native Rayleigh identity
\begin{equation}
 \tau\sum_i c_i^2=E(c).
\end{equation}
Since $(x-y)^2\le2x^2+2y^2$ and shifts preserve the squared sum, each direction contributes at most $4\sum_i c_i^2$ before weighting. The total weight is 24. It follows that $E(c)\le96\sum_i c_i^2$.

For a nonzero mode ($0<\sum_i c_i^2$), the formal massless enclosure in \src{FiniteBoxEnergy} is
\begin{equation}
 \boxed{0\le\tau\le96.}
\end{equation}
For the separate matter tangent the same argument after subtracting 361 from the spectral parameter gives
\begin{equation}
 \boxed{361\le\tau\le457.}
\end{equation}
The latter is \texttt{finite\_\allowbreak{}matter\_\allowbreak{}helmholtz\_\allowbreak{}spectral\_\allowbreak{}band} in \src{MassiveSpectrum}; its hypothesis is $F_\Psi c=-\tau c$ for the real matter force. These are \emph{enclosures}, not a statement that all intermediate values occur, nor a measured-frequency interval. Native time-discretization stability, where applicable, must still be checked separately. The unscaled parameter $\tau$ in the finite stationary algebra may be an arbitrary real number, including those outside these ranges.

At $\tau=0$ the massless homogeneous problem has distinct constant solutions whenever the finite site set is nonempty, as does the matter homogeneous problem at $\tau=361$. These are explicit nonuniqueness witnesses (\src{MassiveResolvent}), not a statement about resonance at every value inside either enclosure. This distinction will be used to formulate a sufficient off-band invertibility condition without an outgoing radiation assumption.
\newpage
\section{Finite forced stationary response}
Allow a supplied real source $f$ on the same finite sites. Define the linear operator $A_\tau=S+\tau I$. For the massless sector, when $\tau<0$ or $\tau>96$, a homogeneous solution must be zero by the enclosure. This proves that $A_\tau$ is injective. Because the domain and codomain are the same finite-dimensional real profile space, Mathlib supplies the standard injective-if-and-only-if-surjective linear map theorem. Thus
\begin{equation}
 (\tau<0\ \lor\ 96<\tau)\quad\Longrightarrow\quad
 \exists! u:\quad (Su)_i+\tau u_i=f_i\quad(\forall i).
 \label{eq:inverse}
\end{equation}
The native injectivity proof and actual Mathlib application are in \src{FiniteBoxResolvent}, with endpoint \texttt{finite\_\allowbreak{}forced\_\allowbreak{}helmholtz\_\allowbreak{}exists\_\allowbreak{}unique}. When $\tau<361$ or $\tau>457$, the translated massless equation with parameter $\tau-361$ likewise proves a unique response to the matter force equation
\[
 (F_\Psi u)_i+\tau u_i=f_i\quad(\forall i).
\]
See \texttt{finite\_\allowbreak{}forced\_\allowbreak{}matter\_\allowbreak{}exists\_\allowbreak{}unique} in \src{MassiveResolvent}.

For the massless case under (\ref{eq:inverse}), write $R_\tau(f)$ for the chosen unique response. Addition and scalar multiplication preserve the forced equation; uniqueness proves $R_\tau(af+bg)=aR_\tau(f)+bR_\tau(g)$ for real $a,b$. Define $\delta_j$ to be the source that is one at site $j$ and zero elsewhere, and define the finite Green response $G_\tau(\cdot,j)=R_\tau(\delta_j)$. The full finite-source reconstruction reads
\begin{equation}
 \boxed{R_\tau(f)(i)=\sum_j f_j G_\tau(i,j).}
\end{equation}
This is the audited theorem \texttt{finite\_\allowbreak{}green\_\allowbreak{}superposition} in \src{GreenResponse}. The finite point response is selected from the unique stationary inverse; no outward traveling wave, measured source amplitude, or infinite-volume kernel is prescribed. The formal existence theorem does not claim a particular numerical inverse algorithm or a physical scattering solution.
\section{Interpretation and open work}
Earlier Klein--Gordon free-wave work on the same framework supplies related dispersion context, and the Young-interference project compares a prepared outgoing trace to an independently defined continuum Helmholtz expression. This project addresses another mathematical question: the exact centered native stationary equivalence and converse, the conditional massless residual, and finite linear stationary inverse. It is not a renamed version of those results, nor a claim of inventing the classical Helmholtz equation.

The remaining gaps are substantive: construct and control refining families of exact native stationary profiles; prove convergence of fields in a justified topology; derive an infinite-volume outgoing Green kernel with appropriate radiation conditions if possible; establish validity beyond selected linear transverse tangents; and calibrate clocks and rulers before translating native constants into physical frequencies, masses or measurable predictions. None of those is asserted here. Formal verification demonstrates the mathematical implications of the explicit starting assumptions and not that this action is a correct physical description of nature.
\newpage
\section{Formal verification and reproducibility}
The source revision for this paper is the exact owner main commit \href{https://github.com/gpartin/LeanHelmholtzDerivation/tree/aa24872b9e8de9400135958fa57bbfac037e4287}{\texttt{aa24872b}}. The unchanged action provider is C19Core at \href{https://github.com/gpartin/C19Core/tree/8a93eee2bf11813d8aabc2bec2dac035f96df7a2}{\texttt{8a93eee2}}. The pinned toolchain is Lean 4.37.0 and the lock resolves Mathlib at \href{https://github.com/leanprover-community/mathlib4/tree/b19a33db3379b26e9dd8e640ee93c4f0548fca0a}{\texttt{b19a33db}}.

The owner repository's exact direct main \href{https://github.com/gpartin/LeanHelmholtzDerivation/actions/runs/53421126324}{verification run 53421126324} completed successfully: 7,877 build jobs, followed by the explicit audit file and tracked dependency-preservation check. The 53 named theorem audit reports list only the standard Lean axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The checks are public and reproducible on the pinned source. They do not imply empirical validation or peer review. The claim audit and proof plan in the exact owner repository document additional discovery coverage limitations.

A reader can inspect the source and reproduce the same owner build in an independent environment using the locked dependencies, as recorded by the hosted workflow:
\begin{verbatim}
git clone https://github.com/gpartin/LeanHelmholtzDerivation
cd LeanHelmholtzDerivation
git checkout aa24872b9e8de9400135958fa57bbfac037e4287
lake build LeanHelmholtzDerivation
lake env lean Audit.lean
\end{verbatim}
The publication's evidence is the above exact owner proof. No claim of independent upstream acceptance is made here. A later upstream acceptance receipt, if one occurs, should identify its actual revision and scope rather than replace the immutable source pin.

{\raggedright\textbf{Selected theorem manifest.} The owner \href{https://github.com/gpartin/LeanHelmholtzDerivation/blob/aa24872b9e8de9400135958fa57bbfac037e4287/Audit.lean}{\texttt{Audit.lean}} enumerates the full audit. Key endpoints used in this paper are the matter and massless monochromatic equivalences; \texttt{action\_\allowbreak{}real\_\allowbreak{}harmonic\_\allowbreak{}iff\_\allowbreak{}spatial}; \texttt{exact\_\allowbreak{}native\_\allowbreak{}family\_\allowbreak{}helmholtz\_\allowbreak{}residual\_\allowbreak{}tends\_\allowbreak{}zero}; \texttt{finite\_\allowbreak{}helmholtz\_\allowbreak{}spectral\_\allowbreak{}band}; \texttt{finite\_\allowbreak{}matter\_\allowbreak{}helmholtz\_\allowbreak{}spectral\_\allowbreak{}band}; \texttt{finite\_\allowbreak{}forced\_\allowbreak{}helmholtz\_\allowbreak{}exists\_\allowbreak{}unique}; \texttt{finite\_\allowbreak{}forced\_\allowbreak{}matter\_\allowbreak{}exists\_\allowbreak{}unique}; and \texttt{finite\_\allowbreak{}green\_\allowbreak{}superposition}. See the linked modules for the precise Lean statements, all hypotheses, and proof terms.\par}

\textbf{AI assistance.} The author directed the research. ChatGPT and Codex were used for AI-assisted research, Lean code development, verification and manuscript preparation. The Lean kernel checks formal statements at the pinned revision; responsibility for the assumptions, interpretation and claims remains distinct from that verification.

\textbf{Manuscript license.} Creative Commons Attribution--NonCommercial--NoDerivatives 4.0 International (CC BY-NC-ND 4.0), for this manuscript only. The proof repository's source licensing is separate.
\paragraph{LeanPool acknowledgment and contributor provenance.} The author thanks the LeanPool maintainers and reviewers for formal-source review, integration and reproducibility checks. Formal verification concerns the mathematical statements under their stated hypotheses; it does not constitute journal peer review, experimental validation or endorsement of the physical model. This edition records the accepted native stationary-wave and finite-box response port. The LeanPool review revision preserved the original source license notice and clarified the scope; this is integration provenance, not an additional mathematical claim. The current accepted proof is \href{https://github.com/LeanPool/lean-pool/pull/1863}{LeanPool PR 1863}, merged 2027-01-03 (UTC), \href{https://github.com/LeanPool/lean-pool/commit/3bf4b388a1eb9471ba7fc97e6e00dd37bafd427d}{immutable merge 3bf4b388}. This acknowledgment-only edition changes neither the mathematical statements nor the source pins of the earlier manuscript.

\end{document}